\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage[
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={The Light-Speed Threshold for Growing Gravitational Modes of Kerr--AdS},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\newcommand{\ax}[2]{\href{https://arxiv.org/abs/#1}{arXiv:#1}, #2}

\begin{document}

\title{The Light-Speed Threshold for Growing Gravitational Modes of Kerr--AdS}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.1.0, 31 December 2026}

\begin{abstract}
We determine which four-dimensional subextremal Kerr--anti-de Sitter black holes admit exponentially growing, non-gauge linearized vacuum gravitational modes with smooth conformal Dirichlet data. Growing modes exist if and only if $|\Omega_H|L>1$, or equivalently $r_+^2<|a|L$, where $L$ is the curvature radius and $\Omega_H$ is measured in the nonrotating frame at infinity. At and below the threshold, matched angular and radial bounds exclude synchronous modes. A Starobinsky current rules out escape to unbounded frequency at fixed azimuthal number $m$ even for arbitrarily small growth rates, allowing continuation from Schwarzschild--AdS. Above the threshold, a boundary oscillator limit and the exact real-frequency horizon flux yield both gravitational polarizations for every sufficiently large co-rotating $|m|$ on each fixed background. Their frequencies satisfy $\omega L=|m|+1+o(1)$ and $\omega L=|m|+2+o(1)$, with strictly positive imaginary parts tending to zero. We reconstruct regular metrics using chiral Hertz potentials and exclude growing modes invisible to the extreme Weyl projections by a first-order Killing-spinor argument.
\end{abstract}

\maketitle

\section{Introduction and Main Result}
\label{sec:intro}

Rotating black holes in anti-de Sitter (AdS) space act as natural resonant cavities for superradiance. Energy extracted from the rotating black hole reflects off the timelike conformal boundary and returns to be amplified again, creating the gravitational ``black hole bomb.'' The relevant causal criterion goes back to Hawking and Reall~\cite{HawkingReall1999}: in the frame that is nonrotating at conformal infinity, the horizon-corotating Killing vector $K_H = \partial_t + \Omega_H \partial_\phi$ stays causal throughout the exterior if and only if $|\Omega_H|L \le 1$, where $L$ is the AdS curvature radius. For matter obeying the dominant energy condition, causality of $K_H$ immediately furnishes a positive exterior energy with nonnegative horizon flux under reflecting boundary conditions.

For vacuum gravity, however, no local positive stress-energy tensor is available, and establishing whether $|\Omega_H|L = 1$ is the exact threshold for linearized gravitational modes has remained subtle on both sides of the boundary. Above the threshold, small-black-hole matched asymptotics~\cite{CardosoDiasYoshida2006}, numerical frequency-domain spectra~\cite{CardosoEtAl2014}, and nonlinear numerical evolution of a single rapidly spinning background~\cite{CheslerLowe2019} exhibit superradiant growth, while the canonical-energy theorem of Green, Hollands, Ishibashi, and Wald~\cite{GreenHollandsIshibashiWald2016} proves nondecay from negative canonical energy without constructing an exponential normal mode. On the Teukolsky level, Graf and Holzegel established mode stability in restricted subextremal regimes~\cite{GrafHolzegel2023,GrafHolzegelErrata}, and Graf constructed sequences of high-$|m|$ stationary (synchronous) modes approaching the light-speed threshold along parameter paths~\cite{Graf2025}. Mode instability above the Hawking--Reall bound has also been announced by Graf~\cite{GrafFields2026}.

We classify exponential modes for each fixed background, including equality. Complete proofs are in the Supplemental Material, Secs.~1--7.

\subsection{Background geometry and mode class}

Consider the four-dimensional Kerr--AdS spacetime with cosmological constant $\Lambda = -3/L^2$ ($L > 0$), mass parameter $M > 0$, and spin parameter $a$ obeying $|a| < L$. Set
\begin{equation}
\Xi = 1 - \frac{a^2}{L^2} > 0, \qquad
\Delta(r) = (r^2 + a^2)\!\left(1 + \frac{r^2}{L^2}\right) - 2Mr.
\label{eq:Delta}
\end{equation}
In the double-$\Xi$ Boyer--Lindquist coordinates $(t_G, r, \theta, \varphi)$ of Refs.~\cite{GrafHolzegel2023,BerensGravelyLupsasca2025}, the metric reads
\begin{align}
ds^2 &= -\frac{\Delta}{\Sigma\Xi^2}(dt_G - a\sin^2\theta\,d\varphi)^2
  + \frac{\Sigma}{\Delta}\,dr^2 + \frac{\Sigma}{U}\,d\theta^2 \nonumber\\
  &\quad + \frac{U\sin^2\theta}{\Sigma\Xi^2}
  \bigl[(r^2+a^2)d\varphi - a\,dt_G\bigr]^2,
\label{eq:metric}
\end{align}
where $\Sigma = r^2 + a^2\cos^2\theta$ and $U = 1 - (a^2/L^2)\cos^2\theta$. The coordinates $(t_G,\varphi)$ rotate relative to infinity; the nonrotating boundary frame $(t,\phi)$ is obtained via
\begin{equation}
t = \frac{t_G}{\Xi}, \qquad \phi = \varphi + \frac{a}{L^2}\,t.
\label{eq:nonrot}
\end{equation}
In $(t,\theta,\phi)$ the induced boundary metric $r^{-2}ds^2|_{r\to\infty}$ is conformally identical to the round Einstein static universe $-dt^2 + L^2(d\tilde\theta^2 + \sin^2\tilde\theta\,d\phi^2)$ with $\sin\tilde\theta = \sin\theta/\sqrt{U}$ on each hemisphere.

We define the \emph{subextremal family} by requiring $|a| < L$ and that $r_+ > 0$ be the largest positive root of $\Delta(r) = 0$ with $\Delta'(r_+) > 0$. Because $\Delta''(r) = 12r^2/L^2 + 2(1+a^2/L^2) > 0$ everywhere, any positive root $r_+$ with $\Delta'(r_+) > 0$ is automatically simple and strictly the largest root. Eliminating $2M = (r_+^2+a^2)(1+r_+^2/L^2)/r_+$ in terms of the dimensionless parameters
\begin{equation}
x = \frac{|a|}{L} \in [0,1), \qquad y = \left(\frac{r_+}{L}\right)^2 > 0,
\label{eq:xy_params}
\end{equation}
the subextremality inequality $\Delta'(r_+) > 0$ takes the exact algebraic form
\begin{equation}
3y^2 + (1 + x^2)y - x^2 > 0.
\label{eq:subext}
\end{equation}
In the nonrotating frame~\eqref{eq:nonrot}, the horizon angular velocity is
\begin{equation}
\Omega_H = \frac{a(1 + r_+^2/L^2)}{r_+^2 + a^2},
\label{eq:OmegaH}
\end{equation}
which obeys the identity
\begin{equation}
|\Omega_H|L - 1 = \frac{(1 - |a|/L)(|a|L - r_+^2)}{r_+^2 + a^2}.
\label{eq:threshold_id}
\end{equation}
Thus the boundary light-speed threshold $|\Omega_H|L = 1$ coincides precisely with the line $y = x$, i.e., $r_+^2 = |a|L$. Along $y = x$ for $x \in (0,1)$, the left-hand side of~\eqref{eq:subext} equals $x(x+1)^2 > 0$, so the threshold lies strictly inside the subextremal region (Fig.~\ref{fig:threshold}).

We study four-dimensional regular linearized vacuum Einstein perturbations $h_{\mu\nu}$ with harmonic dependence $e^{-i\omega t + i m \phi}$ ($m \in \mathbb{Z}$, $\operatorname{Im}\omega > 0$) that are not pure gauge and satisfy:
\begin{enumerate}
\item fixed Einstein-cylinder conformal boundary metric (standard conformal Dirichlet condition);
\item standard smooth conformal Dirichlet regularity, meaning that in units $L=1$ and a geodesic defining coordinate $z$ the rescaled metric $\hat g = z^2 g$ admits a smooth Fefferman--Graham expansion $\hat g = dz^2 + g_0 - z^2\operatorname{Sch}(g_0) + z^3 g_3 + O(z^4)$ with the induced curvature traces; $\operatorname{Sch}$ is the three-dimensional Schouten tensor;
\item smoothness across the rotation axis and across the future event horizon $\mathcal{H}^+$ in regular ingoing coordinates;
\item finite renormalized canonical energy on a smooth horizon-crossing asymptotically constant-time slice.
\end{enumerate}

\subsection{Main result and physical mechanism}

\medskip
\noindent\emph{Theorem.} Within the subextremal Kerr--AdS$_4$ family~\eqref{eq:subext}, a background admits an exponentially growing ($\operatorname{Im}\omega > 0$), non-gauge linearized vacuum Einstein mode in the regular class above if and only if
\begin{equation}
\boxed{\; r_+^2 < |a|L \quad\Longleftrightarrow\quad |\Omega_H|L > 1.\;}
\label{eq:main_threshold}
\end{equation}
Equality $r_+^2 = |a|L$ belongs to the no-growth side. Specifically:
\begin{itemize}
\item \emph{Necessity (all modes):} On the closed slow side $r_+^2 \ge |a|L$, no growing non-gauge mode exists for any integer $m$, any angular branch, or any overtone.
\item \emph{Converse (large $|m|$):} On every fixed background of the open fast side $r_+^2 < |a|L$, for all sufficiently large co-rotating integers $|m|$ (with a background-dependent lower cutoff), both gravitational polarizations admit growing modes on the lowest angular branch with
\begin{equation}
\omega L = |m| + 1 + o(1), \qquad \omega L = |m| + 2 + o(1),
\label{eq:asymptotics}
\end{equation}
whose imaginary parts are strictly positive and tend to zero as $|m| \to \infty$.
\end{itemize}

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{threshold.pdf}
\caption{Analytic parameter diagram of subextremal Kerr--AdS$_4$ black holes in dimensionless coordinates $x = |a|/L$ and $y = (r_+/L)^2$. Subextremal backgrounds lie strictly above the dashed extremality curve $3y^2 + (1+x^2)y - x^2 = 0$. The solid light-speed threshold $y = x$ ($|\Omega_H|L = 1$) belongs to the closed no-growth region $y \ge x$; every point in the open fast wedge below $y = x$ and above extremality admits growing gravitational modes in both polarizations for sufficiently large co-rotating $|m|$.}
\label{fig:threshold}
\end{figure}

The offsets $+1$ and $+2$ in~\eqref{eq:asymptotics} are the pure-AdS gravitational normal-mode offsets known from Ref.~\cite{CardosoEtAl2014}, Eqs.~(4.5) and~(4.8). Physically, the modes governing existence on the fast side hug the equator near conformal infinity, with phase speed approaching boundary light speed from above. Whenever $|\Omega_H|L > 1$, both reflected polarizations therefore see negative horizon detuning $\operatorname{Re}\omega - m\Omega_H < 0$ at sufficiently large co-rotating $|m|$. Yet a naive expansion to any algebraic order in $1/|m|$ cannot certify growth: a centrifugal barrier isolates the outer wave from the horizon, so a power-law remainder could mask the sign of a small imaginary displacement.

We resolve these two scales separately. On the fast side (Sec.~\ref{sec:fast}), barrier monotonicity selects the decaying solution of a stretched boundary harmonic oscillator, yielding transverse real slopes of opposite sign for the two polarizations in opposite Riccati charts; the \emph{exact} real-axis horizon Wronskian flux then fixes the sign of the imaginary displacement without subtracting nearby frequencies. On the slow side (Sec.~\ref{sec:slow}), matched angular and radial comparison inequalities exclude real crossings up to and including $r_+^2 = |a|L$, while an exact pre-asymptotic Starobinsky current rules out high-frequency escape at fixed $m$ even when the growth rate vanishes, allowing holomorphic continuation from the Schwarzschild--AdS anchor. Section~\ref{sec:metric} bridges curvature and metric perturbations: boundary curvature jets establish necessity for every $m$, chiral Hertz inputs and boundary Cotton inversion establish metric sufficiency for $|m| \ge 2$, and a first-order Killing-spinor argument eliminates the extreme-Weyl kernel at any growing frequency.

\section{Boundary transfer and the crossing sign}
\label{sec:transfer}

For the analysis in Secs.~\ref{sec:transfer}--\ref{sec:metric}, we set $L = 1$ and $a \ge 0$ (axial reflection handles $a < 0$, and units are restored in Sec.~\ref{sec:discussion} and Supplemental Material, Sec.~7). Write $R = r_+$, $P(r) = r^2 + a^2$, $b = \Xi m$, and the Boyer--Lindquist shifted frequency
\begin{equation}
\nu = \omega - am, \qquad K(r) = \nu P(r) - ab,
\label{eq:nuK}
\end{equation}
so that $e^{-i\omega t + im\phi} = e^{-i\nu t_G/\Xi + im\varphi}$ and the horizon momentum is $K(R) = P(R)(\omega - m\Omega_H)$. Define the tortoise coordinate $\rho = r_*$ by $d\rho/dr = P/\Delta$ with $\rho(\infty) = 0$.

Let $F(r)$ denote the unrescaled ingoing spin $-2$ radial Teukolsky function at $(\omega, m)$ (not at the conjugate frequency), solving
\begin{align}
&\Delta F'' - \Delta' F' \nonumber\\
&\quad + \left(6r^2 - \lambda + \frac{K^2 + 2iK\Delta'}{\Delta} - 8i\nu r\right) F = 0,
\label{eq:radialF}
\end{align}
where primes denote $r$ derivatives and $\lambda$ is the separation constant in the Graf--Holzegel convention~\cite{GrafHolzegel2023}. At the horizon we normalize $F \sim \Delta^2\exp(-i\int (K/\Delta)\,dr)$ with unit amplitude. Passing to $y = \sqrt{P}\,F/\Delta$ removes the first tortoise derivative, $\ddot y = V_- y$ (dots denote $\partial_\rho$; $V_\mp$ are given explicitly in Appendix~\ref{app:transfer}), and yields the boundary data
\begin{equation}
u = y(0), \qquad v = \dot y(0),
\label{eq:uv}
\end{equation}
which coincide with those of $F/P^{3/2}$.

The fourth-order radial Teukolsky--Starobinsky operator maps $y$ to the spin $+2$ normalized variable
\begin{equation}
Y = Ty = \sqrt{P}\,\Delta\!\left(\partial_r - \frac{iK}{\Delta}\right)^4 F,
\label{eq:Ydef}
\end{equation}
satisfying $\ddot Y = V_+ Y$. Using $Ty$ rather than an independently normalized spin $+2$ ingoing solution avoids a singular horizon normalization at synchronism $K(R) = 0$. At conformal infinity, the boundary data of $Y$ are related to $(u,v)^t$ by a polynomial matrix $A(\nu,\lambda)$ valid at all complex frequencies (Appendix~\ref{app:transfer} and Supplemental Material, Sec.~1):
\begin{equation}
\begin{pmatrix} Y(0) \\ \dot Y(0) \end{pmatrix} = A\begin{pmatrix} u \\ v \end{pmatrix},
\qquad
A = \begin{pmatrix} -p_0 + i\mu & -ip_1 \\ -ip_2 & -p_0 - i\mu \end{pmatrix},
\label{eq:Amatrix}
\end{equation}
where $\mu = 12M\nu$ and $p_0, p_1, p_2$ are the explicit real-coefficient polynomials of Eq.~\eqref{eq:pj}. With the reflection matrix $J = \operatorname{diag}(1,-1)$ reversing the normal derivative,
\begin{equation}
JA = i\mu I + B, \qquad
B = \begin{pmatrix} -p_0 & -ip_1 \\ ip_2 & p_0 \end{pmatrix}, \qquad
B^2 = s^2 I,
\label{eq:JB}
\end{equation}
where $s^2 = p_0^2 + p_1 p_2$ is the angular Starobinsky constant ($\aleph$ in Ref.~\cite{GrafHolzegel2023}).

As derived geometrically in Sec.~\ref{sec:metric}, fixing the boundary conformal metric imposes equal boundary values and opposite normal derivatives on the matched spin $\pm 2$ pair~\cite{DiasSantos2013,GrafHolzegel2023}, i.e., $JA(u,v)^t$ must be proportional to $(u,v)^t$. For $s\ne 0$ this selects the two eigenlines of $B$, labeled by the polarization sign $\epsilon = \pm 1$:
\begin{equation}
B\begin{pmatrix} u \\ v \end{pmatrix} = \epsilon s \begin{pmatrix} u \\ v \end{pmatrix}.
\label{eq:eigenlines}
\end{equation}
Projectively, these lines are covered by two complementary Riccati charts:
\begin{align}
\frac{v}{u} &= z_\epsilon := i\,\frac{p_0 + \epsilon s}{p_1} && (u p_1 \ne 0),
\label{eq:chart1}\\
\frac{u}{v} &= \frac{1}{z_\epsilon} = i\,\frac{p_0 - \epsilon s}{p_2} && (v p_2 \ne 0),
\label{eq:chart2}
\end{align}
which are mutually reciprocal by $p_0^2 + p_1 p_2 = s^2$. Where a displayed quotient has a removable singularity we use the regular local eigenline from Eq.~\eqref{eq:eigenlines}.

For any \emph{real} frequency $\nu \in \mathbb{R}$, the potentials of $Y$ and $\bar y$ are identical ($V_+ = \bar V_-$), so their Wronskian is radially conserved. Evaluating $H = \operatorname{Im}(Y\dot{\bar y} - \dot Y\bar y)$ at infinity and at the horizon gives the exact flux identity (Supplemental Material, Sec.~1)
\begin{align}
H &= 2p_0\operatorname{Im}(v\bar u) + 2\mu\operatorname{Re}(v\bar u)
  - p_1|v|^2 + p_2|u|^2 \nonumber\\
  &= 8K(R)\bigl[\Delta'(R)^2 + K(R)^2\bigr]\bigl[\Delta'(R)^2 + 4K(R)^2\bigr].
\label{eq:flux}
\end{align}
Writing the Riccati residuals $f = v/u - z_\epsilon$ (when $u \ne 0$) and $g = u/v - 1/z_\epsilon$ (when $v \ne 0$) for real $s > 0$, substituting $p_0^2 + p_1 p_2 = s^2$ collapses~\eqref{eq:flux} exactly in both charts:
\begin{align}
\frac{H}{|u|^2} &= 2\mu\operatorname{Re} f - 2\epsilon s\operatorname{Im} f - p_1|f|^2,
\label{eq:Hchart1}\\
\frac{H}{|v|^2} &= 2\mu\operatorname{Re} g - 2\epsilon s\operatorname{Im} g + p_2|g|^2.
\label{eq:Hchart2}
\end{align}

These identities immediately reveal why the real shooting diagnostic alone does not settle the sign of growth across a synchronous crossing. Along a smooth path of backgrounds parameterized by $t$, let $z = \omega - m\Omega_H$ and suppose a simple root crosses $z = 0$ at $f = 0$ with $s > 0$. Differentiating~\eqref{eq:Hchart1} at $z = 0$, $f = 0$ gives $\mu\operatorname{Re} f_z - \epsilon s\operatorname{Im} f_z = c > 0$ and $\mu\operatorname{Re} f_t - \epsilon s\operatorname{Im} f_t = 0$, where $c = 4P(R)\Delta'(R)^4/|u|^2$. Eliminating $f_t$ from $f_z z'(t) + f_t = 0$ yields
\begin{equation}
\operatorname{Im} z'(t) = -\frac{c}{\epsilon s |f_z|^2}\,
  \frac{d}{dt}\operatorname{Re} f(0,t),
\label{eq:crossing}
\end{equation}
with the identical formula in the reciprocal chart $g$ near the vertical line $u = 0$ (replacing $|u|^2$ by $|v|^2$). Where both charts are defined, Graf's shooting quantity~\cite{Graf2025} is $Q = 2\operatorname{Re}(\bar u v) = 2|u|^2\operatorname{Re} f = 2|v|^2\operatorname{Re} g$, so
\begin{equation}
\operatorname{sign}\operatorname{Im} z'(t) = -\epsilon\,\operatorname{sign}\frac{dQ(0,t)}{dt}.
\label{eq:crossing_sign}
\end{equation}
The direction of crossing into the upper half-plane depends on the polarization label $\epsilon = \pm 1$ as well as on the orientation of $Q$, consistent with the distinct low-harmonic onset orderings seen numerically in Ref.~\cite{CardosoEtAl2014}. Finding a synchronous contact on a parameter path does not by itself place a growing mode on a prescribed terminal supercritical background. We therefore establish nonexistence on the closed slow side globally at fixed $m$, and construct growing roots directly on each fixed supercritical background.

\section{Exclusion on the Closed Slow Side}
\label{sec:slow}

Throughout this section we assume $R^2 \ge a$ ($0 \le a < 1$). We exclude real-frequency Teukolsky modes everywhere on this closed set, prove uniform boundedness of upper-half-plane zeros at fixed $m$ along a path to Schwarzschild--AdS, and transport the zero count to the entire closed slow side (Supplemental Material, Secs.~2 and~3).

\subsection{Matched angular and radial bounds at synchronism}
\label{sec:sync}

Consider first real synchronous modes, $\omega = m\Omega_H$, where $K(R) = 0$. By polar reflection we may take $m \ge 0$. Then $\nu = ab/P(R) = m(1-a)\delta$ with $\delta = a(1+a)/P(R) \in [0,1]$ (the upper bound $\delta \le 1$ is equivalent to $R^2 \ge a$).

In the variable $x = \cos\theta$, with $U = 1 - a^2 x^2$ and $p(x) = (1-x^2)U$, the separated spin $+2$ angular operator is $-\partial_x(p\partial_x) + G$ on $(-1,1)$ with the smooth spin-weighted pole domain ($G$ is given in Eq.~\eqref{eq:Gpot}). For every $m \ge 0$ and every angular branch,
\begin{equation}
\lambda - \nu^2 \ge -6a.
\label{eq:ang_bound}
\end{equation}
For $m \ge 2$, completing the potential square as in Ref.~\cite{GrafHolzegel2023}, Eq.~(5.19), gives $G - \nu^2 + 6a = 2 + 2a^2(1-x^2) + 6a + w_0^2/p - 4(1+a)^2 + D$, where $w_0 = bx + 2(1+a)(1-ax^2)$ and
\begin{equation}
D = \frac{\Xi(1-\delta)(1-a)}{1-a^2 x^2}
  \bigl[(1+a+\delta(1-a))m^2 - 4amx\bigr] \ge 0.
\label{eq:Ddef}
\end{equation}
Rather than bounding the gradient term separately, we combine it with the spin potential via $w = w_0 - ap/(1-ax)$. Integrating by parts rewrites the shifted angular quadratic form identically as (Supplemental Material, Sec.~2)
\begin{align}
&\int_{-1}^1 \!\left[p\left|S_x + \frac{w}{p}S\right|^2+(D+J_a)|S|^2\right] dx,\nonumber\\
& J_a=\frac{2a(1-a)(1+x) + (b-2\Xi)(1+ax)}{1-ax}.
\label{eq:ang_square}
\end{align}
Both terms in the integrand of~\eqref{eq:ang_square} is pointwise nonnegative for $m \ge 2$ (since $b - 2\Xi = \Xi(m-2) \ge 0$), and the endpoint contribution $[w|S|^2]_{-1}^1$ vanishes, including at the regular nonvanishing pole $m = 2$, $x = -1$ where $w(-1) = 0$. For $m = 0$, $\nu = 0$ and $G \ge 2$ directly from~\eqref{eq:Gpot}. For $m = 1$, the alternative square of Ref.~\cite{GrafHolzegel2023}, Eq.~(5.18), yields
\begin{align}
G - \nu^2 &= 2 + 2a^2(1-x^2) - (1+a)^2 + D \nonumber\\
  &\quad + \frac{[2\Xi x + (1+a)(1-ax^2)]^2}{p},
\label{eq:m1_square}
\end{align}
and since $\Xi/U \le 1$ and $1+a-4a \ge -2a$, we have $D \ge -2a(1-a)$, whence $G - \nu^2 + 6a \ge (1+a)^2 > 0$. This establishes~\eqref{eq:ang_bound} with no low-$m$ exception.

On the radial side, we introduce the cubic comparison function
\begin{equation}
F_0(r) = (r - R)^2(r + 2R) = r^3 - 3R^2 r + 2R^3 > 0
\label{eq:F0}
\end{equation}
on $(R,\infty)$. Its double zero at $r = R$ matches the horizon behavior of regular synchronous solutions, while its vanishing $r^2$ coefficient matches the boundary expansion at infinity without introducing an $O(r^{-1})$ correction. Direct differentiation gives the exact effective potential
\begin{align}
C(r) &:= -\frac{\Delta F_0'' - \Delta' F_0' + 6r^2 F_0}{F_0} \nonumber\\
  &= \frac{3\bigl[(R^2+a^2)(1+R^2) + 2R^3 r\bigr]}{R(2R+r)}.
\label{eq:Cpot}
\end{align}
As a fractional linear function of $r \in (R,\infty)$, $C(r)$ interpolates monotonically between its endpoint values
\begin{equation}
C(R) = 3R^2 + 1 + a^2 + \frac{a^2}{R^2}, \qquad C(\infty) = 6R^2.
\label{eq:Cends}
\end{equation}
Crucially, for $R^2 \ge a$ we have $C(\infty) = 6R^2 \ge 6a$, whereas $C(R) \ge 4a + 1 + a^2 = 6a + (1-a)^2 > 6a$ because $a < 1$. Therefore,
\begin{equation}
C(r) > 6a \qquad \text{strictly for all } R < r < \infty,
\label{eq:Cstrict}
\end{equation}
\emph{including at exact threshold equality} $R^2 = a$ where $C(\infty) = 6a$. Moreover, $\Delta(r) - (r^2-R^2)^2$ is a quadratic vanishing at $r = R$ with positive leading coefficient $1 + a^2 + 2R^2$ and positive derivative $\Delta'(R)$ at $R$, so $\Delta(r) \ge (r^2-R^2)^2$ throughout $[R,\infty)$.

Now substitute $F = F_0 g$ into~\eqref{eq:radialF} at synchronism, multiply by $\bar g F_0/\Delta^2$, integrate over $(R,\infty)$, and take the real part. Since a regular synchronous branch satisfies $F/\Delta^2$ smooth at $R$, the horizon boundary term vanishes; at infinity $\sqrt{P}\,F_0/\Delta = 1 + O(r^{-2})$, so the boundary term equals $\operatorname{Re}(\bar u v)$. Hence
\begin{align}
&\operatorname{Re}(\bar u v) = \int_R^\infty \Biggl[\frac{F_0^2}{\Delta}|g'|^2 \nonumber\\
&\quad + \frac{|F|^2}{\Delta^2}\left(C(r) + \lambda - \nu^2\frac{(r^2-R^2)^2}{\Delta}\right)\Biggr] dr > 0
\label{eq:radial_id}
\end{align}
for any nonzero solution, where strict positivity follows from~\eqref{eq:ang_bound}, \eqref{eq:Cstrict}, and $(r^2-R^2)^2/\Delta \le 1$. Smoothness likewise excludes the lower horizon branch for the spin $+2$ partner~\cite{GrafHolzegel2023,GrafHolzegelErrata,Graf2025}, and matching the conjugate regular pairs via $J$ forces $\operatorname{Re}(\bar u v) = 0$, contradicting~\eqref{eq:radial_id}.

Real \emph{nonsynchronous} frequencies ($K(R) \ne 0$) are ruled out directly by~\eqref{eq:flux} and the positivity of the real-frequency angular Starobinsky constant $s^2 > 0$, proved via the polynomial kernel obstruction in item~4 of the Graf--Holzegel errata~\cite{GrafHolzegelErrata} (see also Ref.~\cite{GrafHolzegel2023}, Corollary~4.2). Because $s > 0$ is real, both eigenlines~\eqref{eq:eigenlines} are real in $(u,-iv)$ up to complex scale, forcing $\operatorname{Re}(v\bar u) = 0$ and hence $H = 0$ via $JA(u,v)^t = (i\mu + \epsilon s)(u,v)^t$, contradicting $K(R) \ne 0$ in~\eqref{eq:flux}.

\subsection{Analytic determinant, separation, and resonances}
\label{sec:det}

To deform into the upper half-plane $\gamma = \operatorname{Im}\nu \ge 0$, take the complexified pair consisting of the spin $+2$ field and the opposite-chirality spin $-2$ field at the same Fourier character (polar reflection yields the other pair). Both share the angular potential $G$ in~\eqref{eq:Gpot}, whose dependence on $\nu$ is a bounded multiplication operator. The eigenvalues of the $\nu = 0$ self-adjoint operator grow at least like $cj^2 - C$ (by form comparison with the round spin-$2$ Laplacian), ensuring arbitrarily large spectral gaps $g$. Taking angular Riesz projections enclosing the spectrum to the left of successive large gaps, the resolvent identity along each vertical bisector bounds their difference from the self-adjoint projections by $O(1/g)$, so these projections converge strongly to the identity. Any nonzero growing curvature pair therefore has a nonzero finite-dimensional angular projection; applying the highest nonzero power of its Jordan nilpotent part produces a genuine separated pair without assuming simplicity of complex angular eigenvalues (Supplemental Material, Sec.~3.1).

The separated spectrum is encoded as the common zero locus of two holomorphic functions of $(\nu,\lambda)$ in $\gamma \ge 0$: the Wronskian $W_{\rm ang}(\nu,\lambda)$ of the two regular angular Frobenius solutions (choosing the nonlogarithmic branch at repeated indicial exponents), and the radial determinant
\begin{equation}
\mathcal{D}(\nu,\lambda) = \det\bigl[(u,v)^t,\, JA(u,v)^t\bigr].
\label{eq:det}
\end{equation}
Because $(u,v)$ come from the ingoing spin $-2$ solution $F$, whose phase-stripped horizon indicial exponent $2$ stays separated from the alternative exponent $2iK(R)/\Delta'(R)$ throughout $\gamma \ge 0$, $\mathcal{D}$ is holomorphic across the closed upper half-plane with no division by $K(R)$.

Two subtleties require accounting: an integer-index horizon resonance where the spin $+2$ equation admits two independent smooth solutions, and zeros of the transform $Ty$. As shown in Supplemental Material, Sec.~3.1, aside from real synchronism (already excluded), both phenomena coincide at the exact locus
\begin{equation}
K(R) = \frac{i}{2}\Delta'(R), \qquad \lambda = 6R(R + i\nu),
\label{eq:resonance}
\end{equation}
where $F = (r-R)^3\exp(i\int (K/\Delta)\,dr)$ solves~\eqref{eq:radialF} and obeys $Ty \equiv 0$. Away from $Ty = 0$, every common zero yields a regular reflecting pair by rescaling $Y$. For fixed $m$, any possibly extraneous zeros on~\eqref{eq:resonance} lie in a compact $(\nu,\lambda)$ set; we simply retain them in the holomorphic zero count and observe that at the Schwarzschild anchor $a = 0$, $R = M = 1$, Eq.~\eqref{eq:resonance} gives $\lambda = -3(1+R^2) < 0$, which is incompatible with $\lambda = \ell(\ell+1) - 2 \ge 0$.

\subsection{Compactness at fixed azimuthal number and complex continuation}
\label{sec:noescape}

Fix $m \in \mathbb{Z}$ and a compact path of subextremal backgrounds in $R^2 \ge a$. Write $\nu = w + i\gamma$ ($\gamma \ge 0$). Taking the normalized angular expectation of~\eqref{eq:Gpot} yields
\begin{equation}
\lambda = A_\theta \nu^2 + B_\theta \nu + C_\theta,
\label{eq:ang_exp}
\end{equation}
with real eigenfunction-dependent coefficients obeying $0 \le A_\theta \le a^2$, $|B_\theta| \le C_m$, and $C_\theta \ge -C_m$. Since $q = \Delta/P^2$ satisfies $a^2 q \le a^2(1+r^2)/P < 1$, we have the uniform positivity bound $1 - q A_\theta \ge c > 0$.

We rule out any sequence of upper-half-plane zeros ($\gamma > 0$) escaping to infinity in $(\nu,\lambda)$ across four exhaustive regimes (Supplemental Material, Secs.~3.2--3.5):

\emph{1. Large imaginary frequency ($\gamma \to \infty$).} For $\gamma > \max D_H + 1$, where $D_H = \Delta'(R)/P(R) > 0$, both normalized fields decay exponentially at the horizon. Integrating $\ddot y = V_- y$ and $\ddot Y = V_+ Y$ against their conjugates, after rescaling $Y$ to the reflected data $J(u,v)^t$, and adding cancels the boundary terms by matched data. The imaginary part has leading term $-2\gamma w(1-qA_\theta)$ with $O_m(\gamma + |w| + 1)$ remainder, forcing $|w|$ bounded; the real part is then bounded below by $c\gamma^2 - C_m(\gamma+1) > 0$, a contradiction. Thus $\gamma$ remains uniformly bounded.

\emph{2. Angular domination ($N^2 = \operatorname{Re}\lambda \to +\infty$, $(1+|w|)/N \to 0$).} In coordinates $(u, v/N)$, Eq.~\eqref{eq:pj} gives $B/N^4 \to \operatorname{diag}(1,-1)$, so $\mathcal{D} = 0$ forces the normalized boundary vector onto a coordinate axis. On the other hand, writing $I = |y|^2$ and $j = \operatorname{Im}(\dot y \bar y)$ yields the exact barrier identities
\begin{equation}
\ddot I = 2|\dot y|^2 + 2\operatorname{Re}V_- I, \qquad
\dot j = \operatorname{Im}V_- I.
\label{eq:barrier}
\end{equation}
On any fixed interval where $\operatorname{Re}V_- \ge c N^2$, $|V_-| \le C N^2$, if $\operatorname{Im}V_-$ keeps one sign from the horizon through the interval and stays bounded away from zero there, then $\dot I > 0$ at its right endpoint for large $N$: otherwise $I$ decreases across the interval, hyperbolic-cosine comparison makes $I$ exponentially larger to the left, and the bound $|j| \le C N I$ (from integrating $\ddot y = V_- y$ twice over a length-$1/N$ segment) contradicts $\int_{-\infty}^{\rho} \dot j\,d\rho = j$ (since $j(-\infty) = 0$). If instead $\operatorname{Re}V_- > 0$ from the horizon onward, convexity gives $\dot I > 0$ immediately. Applying this dichotomy according to whether $|\operatorname{Re}k(R)|$ stays bounded below or tends to zero gives $\dot I > 0$ from a fixed radius out to infinity. Stretching $\tau = -N\rho$ yields a bounded nonzero solution of $y_{\tau\tau} = y$ on $[0,\infty)$, so $v/N = u \ne 0$ in the limit, contradicting both coordinate axes.

\emph{3. Real-frequency domination with $\beta = 0$.} By~\eqref{eq:ang_exp}, after conjugation and reversal of $m$ if needed, it remains to take $w \to +\infty$ with $\operatorname{Re}\lambda/w^2 \to \beta \in [0,\infty)$. Choose a fixed horizon collar $\rho \le \rho_0 < 0$ on which $p_r = \sqrt{1 - \beta q} > 0$. Setting $\alpha = \sqrt{V_-}$ approaching $D_H - ik(R)$ at $\rho \to -\infty$, the WKB logarithmic derivative $l = \alpha - \dot\alpha/(2\alpha)$ leaves an exponentially decaying residual $O(e^{c_0\rho})$, and a Volterra contraction on the collar selects the ingoing branch with
\begin{equation}
\frac{\dot y(\rho_0)}{w\,y(\rho_0)} = -i\sqrt{1 - \beta q(\rho_0)} + o(1).
\label{eq:collar_in}
\end{equation}
When $\beta = 0$, variation of constants changes the normalized WKB coefficients by $O(1/w)$ on $[\rho_0,0]$, giving $v/(wu) \to -i$. Yet in coordinates $(u, v/w)$, $B/w^4$ approaches a nilpotent matrix with first row $(8,8i)$ and zero eigenvalues, which cannot admit $(1,-i)^t$ as an eigenvector.

\emph{4. Critical high frequency ($0 < \beta < \infty$), including vanishing growth $\gamma \to 0^+$.} Put $h = 1/w$, $I_0 = [\rho_0, 0]$, $t = 1 - \beta q$ (using limiting coefficients), and normalize $\int_{I_0} E\,d\rho = 1$ with $E = |y|^2 + |h\dot y|^2$. In coordinates $(u, hv)$, $h^4 B$ has separated limiting eigenvalues $\pm\beta^2$ and differs from its real-parameter counterpart by $O(\gamma h)$. Since the real-parameter eigenspaces are real lines in $(u, -ihv)$, spectral projection perturbation at a zero of $\mathcal{D}$ yields
\begin{equation}
|\operatorname{Re}(v\bar u)| \le C\gamma E(0), \qquad
|\operatorname{Im}(i\mu + \epsilon s)| \le C(w + \gamma w^3).
\label{eq:bdry_est}
\end{equation}
Furthermore, $hE(0)$ and $hE(\rho_0)$ both tend to zero, \emph{including in the grazing case} $t_{\rm end} = 0$: rescaling inward by $h$ at either endpoint produces a solution of $f'' = -t_{\rm end} f$ on the half-line; if $hE_{\rm end}$ remained bounded below, Fatou's lemma would yield a nonzero $L^2$ limit, which is impossible for $t_{\rm end} \ge 0$ (including $t_{\rm end} = 0$), while for $t_{\rm end} < 0$ at infinity the unique $L^2$ solution has strictly nonzero real logarithmic derivative, forbidden by~\eqref{eq:bdry_est}.

Now consider the exact real current $H(\rho) = \operatorname{Im}(Y\dot{\bar y} - \dot Y\bar y)$ on $I_0$. At the boundary, $H(0) = 2\operatorname{Im}(i\mu + \epsilon s)\operatorname{Re}(v\bar u)$, so~\eqref{eq:bdry_est} and $hE(0) \to 0$ give
\begin{equation}
H(0) = o(\gamma w^5) \qquad (\gamma > 0).
\label{eq:H0_small}
\end{equation}
To evaluate $H(\rho_0)$ and $\dot H$, note that the principal part of $T$ on $I_0$ is $q^{-2}(\partial_\rho - iw)^4$; reducing higher derivatives via $\ddot y = V_- y$ yields uniformly on $I_0$
\begin{equation}
h^4 Y = q^{-2}\bigl[(1+6t+t^2)y + 4i(1+t)h\dot y\bigr] + o(1)E^{1/2},
\label{eq:h4Y}
\end{equation}
with $h^5 \dot Y$ obtained by replacing $(y, h\dot y)$ inside the brackets by $(h\dot y, -ty)$. Evaluating at $\rho_0$ via~\eqref{eq:collar_in} gives $h^5 H(\rho_0)/|y(\rho_0)|^2 \to 2\sqrt{t}(1+\sqrt{t})^4/q^2 > 0$, hence $H(\rho_0) > 0$.

We differentiate $H(\rho)$ \emph{before} taking the high-frequency limit:
\begin{equation}
\dot H = \operatorname{Im}\bigl[(\bar V_- - V_+)Y\bar y\bigr],
\label{eq:Hdot}
\end{equation}
where by~\eqref{eq:ang_exp} and~\eqref{eq:Vpm} the exact difference retains an overall factor of $\gamma$:
\begin{equation}
\bar V_- - V_+ = 4i\gamma w(1 - q A_\theta) + O(\gamma).
\label{eq:Vdiff}
\end{equation}
Pass to subsequential weak limits $d\eta$, $d\zeta$, $d\chi$ on $I_0$ of $|y|^2 d\rho$, $|h\dot y|^2 d\rho$, and $h\dot y\bar y\,d\rho$. Integrating by parts against smooth test functions using $h^2\ddot y = (-t + o(1))y$ and $hE(0), hE(\rho_0) \to 0$ yields $d\zeta = t\,d\eta$. Hence $\operatorname{supp}(d\eta) \subset \{0 \le t < 1\}$ (since $\beta > 0$), localized Cauchy--Schwarz gives $|d\chi| \le \sqrt{t}\,d\eta$, and $\int_{I_0}(1+t)\,d\eta = 1$ makes $d\eta$ nonzero. Substituting~\eqref{eq:h4Y}--\eqref{eq:Vdiff} and dividing by $4\gamma w^5$ cancels $\gamma$ identically:
\begin{align}
&\liminf \frac{H(0) - H(\rho_0)}{4\gamma w^5} \nonumber\\
&\quad \ge \int_{I_0} (1 - qA_\theta)q^{-2}(1 - \sqrt{t})^4\,d\eta > 0.
\label{eq:Hliminf}
\end{align}
Here $(1+6t+t^2) - 4(1+t)\sqrt{t} = (1-\sqrt{t})^4 > 0$ on $\operatorname{supp}(d\eta)$. This strictly positive lower limit contradicts $H(\rho_0) > 0$ and~\eqref{eq:H0_small}, ruling out escape even along stably trapped sequences with arbitrarily small positive growth rate $\gamma \to 0^+$.

\emph{Complex continuation.} Connect any background in $R^2 \ge a$ to the Schwarzschild anchor $(R=1, a=0)$ by reducing $a$ to $0$ at fixed $R$ and then varying $R$ to $1$ at $a = 0$, staying subextremal throughout. By Sec.~\ref{sec:sync} and the four no-escape estimates above, for each fixed $m$ all common zeros of $(W_{\rm ang}, \mathcal{D})$ in $\gamma \ge 0$ stay strictly inside a large bounded open upper half-box along the entire path. Any positive-dimensional analytic component inside that box would be a compact positive-dimensional complex analytic subset of $\mathbb{C}^2$, contradicting the maximum principle; hence common zeros are isolated, each carries strictly positive holomorphic multiplicity, and the topological degree on the box boundary is invariant along the path (Supplemental Material, Sec.~3.6). At the Schwarzschild anchor $R = M = 1, a = 0$, Ref.~\cite{GrafHolzegel2023}, Theorem~1.12, excludes growing Teukolsky modes and Sec.~\ref{sec:det} excludes extraneous zeros on~\eqref{eq:resonance}. The degree therefore remains zero across the entire closed slow side $R^2 \ge a$, excluding every growing Teukolsky mode for every $m$.

\section{Two Growing Modes on the Open Fast Side}
\label{sec:fast}

Fix any subextremal background on the open fast side $0 < R^2 < a < 1$. Set $c = 1 - a > 0$, take co-rotating integers $m \to +\infty$, and parameterize the frequency by
\begin{equation}
\omega = m + d, \qquad \nu = cm + d,
\label{eq:detuning}
\end{equation}
with $d$ restricted to small fixed complex disks centered at $d = 1$ and $d = 2$ (all constants below may depend on the fixed background; Supplemental Material, Sec.~4).

\subsection{Equatorial angular localization}

On the lowest angular branch $\ell = m$, subtracting $c^2 m^2$ from the angular potential~\eqref{eq:Gpot} leaves $m^2\Xi^2 x^2/p$ at order $m^2$, while at $x = 0$ the order-$m$ term is $-2acd\,m$ and the odd spin term is bounded by $Cm|x|/p$. For real bounded $d$, absorbing the odd term outside a central interval and completing the square inside yields a uniform lower bound $m^{-1}\int p|S'|^2 dx + \int(c_1 m x^2/p - C)|S|^2 dx$ for the shifted form divided by $m$. Dilating to the equatorial coordinate $X = \sqrt{m\Xi}\,x$ produces the limiting harmonic oscillator $\Xi(-\partial_X^2 + X^2) - 2acd$ (matching the equatorial scaling of Ref.~\cite{Graf2025}, Lemma~3.1), whose first two eigenvalues are separated by the gap $2\Xi$. Varying $d$ by $\eta \in \mathbb{C}$ perturbs the scaled potential by a bounded multiplication of norm $O(|\eta|)$; the resolvent Neumann series therefore preserves the simple lowest eigenvalue on small complex disks around $1$ and $2$, yielding locally uniformly and holomorphically in $d$
\begin{equation}
\lambda = c^2 m^2 + m(\Xi - 2acd) + o(m), \qquad \ell = m.
\label{eq:lambda_fast}
\end{equation}

\subsection{Turning point, barrier connection, and boundary oscillator}

Substituting~\eqref{eq:detuning} and~\eqref{eq:lambda_fast} into~\eqref{eq:Vpm} yields the leading real radial potential
\begin{equation}
\frac{V_-}{m^2} \longrightarrow V_2(r) = c^2\,\frac{\Delta - (r^2-a)^2}{P^2}
  = \Xi^2\,\frac{r(r - r_c)}{P^2},
\label{eq:V2}
\end{equation}
with a single finite turning point
\begin{equation}
r_c = \frac{2M}{(1+a)^2}.
\label{eq:rc}
\end{equation}
Because $R^2 < a$, we have $V_2(R) < 0$ whereas $V_2(\sqrt{a}) = c^2\Delta(\sqrt{a})/P(\sqrt{a})^2 > 0$, so $R < r_c < \sqrt{a}$.

Choose two fixed radii $r_c < r_1 < r_2 < \sqrt{a}$ strictly \emph{beyond} the turning point. For real $d$, the leading imaginary potential satisfies
\begin{equation}
\frac{\operatorname{Im}V_-}{m} \longrightarrow
  \frac{c\bigl[8r\Delta - 2(r^2-a)\Delta'\bigr]}{P^2} > 0
  \qquad (R \le r \le r_2),
\label{eq:ImV_fast}
\end{equation}
because $r^2 < a$ and $\Delta' > 0$ on the entire exterior (as $\Delta'' > 0$ and $\Delta'(R) > 0$). Shrinking the complex $d$-disks preserves a strict positive lower bound in~\eqref{eq:ImV_fast} as well as $D_H + \operatorname{Im}d > 0$. Applying the barrier lemma~\eqref{eq:barrier} with $N = m$ on $[r_1, r_2]$ proves that the ingoing solution obeys $\partial_\rho|y|^2 > 0$ at $r_2$: this is the exact connection across the turning point.

Set $k_m = \sqrt{m\Xi}$ and stretch the boundary tortoise variable to $\tau = -k_m \rho \ge 0$. On $r \ge r_2$, $V_2 \ge c_2\rho^2$ and $V_- = m^2 V_2 + O(m)$ uniformly, so $|y|^2$ continues to increase outward whenever $\tau \ge T$ for a fixed large $T$. Near infinity, $V_2 = \Xi^2\rho^2 + O(|\rho|^3)$, the order-$m$ constant is $\Xi - 2acd - 2cd = \Xi(1-2d)$, and $S/m = O(|\rho|)$, so on every compact $\tau$-interval the radial equation converges to the harmonic oscillator
\begin{equation}
f_{\tau\tau} = (\tau^2 + 1 - 2d) f.
\label{eq:osc}
\end{equation}
Normalizing $(y, \partial_\tau y)$ to unit norm at $\tau = T$, any subsequential limit on $[0,\infty)$ is a nonzero solution of~\eqref{eq:osc} that remains bounded on $[T,\infty)$ by outward monotonicity of $|y|^2$. Since~\eqref{eq:osc} has a unique decaying line $f_d(\tau) \propto D_{d-1}(\sqrt{2}\tau) \sim e^{-\tau^2/2}\tau^{d-1}$ as $\tau \to \infty$ (with the independent solution growing like $e^{\tau^2/2}\tau^{-d}$), the projective boundary data of $y$ converge locally uniformly and holomorphically on both disks without requiring an estimate of the tunneling width.

\subsection{Signing the complex roots in both Riccati charts}

Inserting~\eqref{eq:detuning} and~\eqref{eq:lambda_fast} into~\eqref{eq:pj} gives $p_0 = -c^4 m^4 + O(m^3)$, $p_1 = -4c^3 m^3 + O(m^2)$, and $s = c^4 m^4 + O(m^3)$ on the positive square-root sheet. The $O(m^5)$ terms in $p_2$ cancel identically, leaving $p_2 = O(m^4)$. Consequently, the two reflecting eigenlines~\eqref{eq:chart1} scale as $z_+ = O(1)$ and $z_- \sim icm/2$. Evaluating the two polarizations in their natural complementary Riccati charts~\eqref{eq:chart1}--\eqref{eq:chart2}, the holomorphic scaled residuals converge locally uniformly to Neumann and Dirichlet oscillator ratios:
\begin{align}
f_{m,+}(d) &= \frac{v/u - z_+}{k_m} \longrightarrow -\frac{f_d'(0)}{f_d(0)}
  && (d \text{ near } 1),
\label{eq:fm_plus}\\
f_{m,-}(d) &= k_m\!\left(\frac{u}{v} - \frac{1}{z_-}\right) \longrightarrow -\frac{f_d(0)}{f_d'(0)}
  && (d \text{ near } 2),
\label{eq:fm_minus}
\end{align}
where primes denote $\partial_\tau$. At $d = 1$ ($f_1 \propto e^{-\tau^2/2}$) and $d = 2$ ($f_2 \propto \tau e^{-\tau^2/2}$), the limiting zeros are simple. Choosing $f_d$ real for real $d$, differentiating~\eqref{eq:osc} in $d$ yields the Wronskian identity $f_d(0)\partial_d f_d'(0) - f_d'(0)\partial_d f_d(0) = 2\int_0^\infty f_d(\tau)^2\,d\tau > 0$. Thus the two limiting real slopes have \emph{opposite signs}:
\begin{equation}
\lim_{m\to\infty} f_{m,+}'(1) < 0, \qquad \lim_{m\to\infty} f_{m,-}'(2) > 0.
\label{eq:slopes}
\end{equation}

For all sufficiently large $m$, Rouch\'e's theorem gives a unique simple complex zero $d_m$ in each small disk, and the nonzero real slope gives a nearby real point $d_*$ where $\operatorname{Re} f_m(d_*) = 0$. At $d_*$, since $\Omega_H > 1$, the horizon momentum $K(R) = P(R)(m + d_* - m\Omega_H)$ is strictly negative, so the exact flux identity~\eqref{eq:flux} enforces $H < 0$ strictly. Evaluating~\eqref{eq:Hchart1}--\eqref{eq:Hchart2} at $d_*$ signs the imaginary residuals in the two charts:
\begin{itemize}
\item Near $d = 1$ ($\epsilon = +1$, value chart): writing $b_+ = \operatorname{Im}(v/u - z_+) = o(k_m)$, Eq.~\eqref{eq:Hchart1} gives $H/|u|^2 = -2s b_+ - p_1 b_+^2 < 0$. Since $s \sim c^4 m^4$ and $|p_1 b_+| = o(m^{7/2})$, the linear term dominates and forces $b_+ > 0$, hence $\operatorname{Im} f_{m,+}(d_*) = b_+/k_m > 0$.
\item Near $d = 2$ ($\epsilon = -1$, reciprocal chart): writing $b_- = \operatorname{Im}(u/v - 1/z_-) = o(1/k_m)$, Eq.~\eqref{eq:Hchart2} gives $H/|v|^2 = +2s b_- + p_2 b_-^2 < 0$. Because $p_2 = O(m^4)$ after the $O(m^5)$ cancellation, $|p_2 b_-| = o(m^{7/2}) \ll s$, forcing $b_- < 0$ and hence $\operatorname{Im} f_{m,-}(d_*) = k_m b_- < 0$.
\end{itemize}

For either residual $f_m$, integrating $f_m'$ along the segment from $d_*$ to $d_m$ gives the exact complex displacement formula
\begin{equation}
d_m - d_* = -\frac{i\operatorname{Im} f_m(d_*)}{\int_0^1 f_m'\bigl(d_* + s'(d_m - d_*)\bigr)\,ds'}.
\label{eq:displacement}
\end{equation}
The denominator has real part matching the corresponding limiting slope~\eqref{eq:slopes} and $o(1)$ imaginary part. Because the sign of $\operatorname{Im} f_m(d_*)$ and the sign of the slope both reverse between $\epsilon = +1$ and $\epsilon = -1$, the imaginary part $\operatorname{Im} d_m = \operatorname{Im}(d_m - d_*)$ is \emph{strictly positive} for both polarizations, regardless of how exponentially tiny the barrier coupling may be. This constructs two growing Teukolsky modes with $\omega_{m,+} = m + 1 + o(1)$ and $\omega_{m,-} = m + 2 + o(1)$ for all sufficiently large $m$ on every fixed fast background, generalizing the small-black-hole matched asymptotics of Ref.~\cite{CardosoDiasYoshida2006} to the full fast region.

\section{Metric Reconstruction, Conformal Boundary Geometry, and Pure-Gauge Kernel}
\label{sec:metric}

Boundary curvature jets and the Killing-spinor kernel analysis establish \emph{necessity for all $m \in \mathbb{Z}$}, whereas chiral Hertz reconstruction and boundary Cotton inversion establish the fixed-source condition for the two families just constructed (Supplemental Material, Secs.~5 and 6).

\subsection{Chiral Hertz reconstruction and bulk regularity}
\label{sec:hertz}

Work in the Kinnersley tetrad and $(-+++)$ signature of Berens, Gravely, and Lupsasca (BGL)~\cite{BerensGravelyLupsasca2025}, with $\zeta = r - ia\cos\theta$. For a complexified metric perturbation, a superscript $c$ denotes the opposite-chirality frame projection (conjugating the differential operator, not the Fourier character or radial amplitude). The two normalized curvature components of one pair are
\begin{equation}
U_+ = \sqrt{P}\,\Delta\,\psi_0, \qquad
U_-^c = \frac{4\sqrt{P}\,\bar\zeta^4\psi_4^c}{\Delta},
\label{eq:Ucurv}
\end{equation}
with the partner pair $(U_+^c, U_-)$ obtained by exchanging chiralities; the factor of $4$ compensates the two factors of $1/2$ in the tetrad leg $n$.

At a complex root of polarization $\epsilon = \pm 1$ from Sec.~\ref{sec:fast}, let $S_+$ be the smooth spin $+2$ angular eigenfunction from~\eqref{eq:lambda_fast} and set $S_- = \mathcal{L}_{-1}\mathcal{L}_0\mathcal{L}_1\mathcal{L}_2 S_+/s$ in the separated convention of Ref.~\cite{BerensGravelyLupsasca2025}, Eq.~(1.19), so that the frame-conjugate ladder operator maps $S_-$ back to $s S_+$ ($s \ne 0$ for large $m$). We form two independent chiral Hertz potentials sharing the \emph{same} Fourier character and ingoing radial function $F$:
\begin{equation}
(\Psi_H,\Psi_H^c) = e^{-i\nu t_G/\Xi + im\varphi} F\,(\epsilon S_-, S_+).
\label{eq:Hertz}
\end{equation}
Because the frame-conjugate spin $-2$ master operator preserves the radial equation at the same frequency while reflecting the polar potential, complexifying the cosmological-constant ingoing radiation gauge map of Ref.~\cite{BerensGravelyLupsasca2025}, Eqs.~(1.13), (1.17), and (3.3a), gives the following pairs after suppression of the common phase:
\begin{align}
 (U_+,U_-^c)&=\tfrac14 S_+\big(Y,(\epsilon s+i\mu)y\big),\\
 (U_+^c,U_-)&=\tfrac{\epsilon}{4} S_-\big(Y,(\epsilon s+i\mu)y\big).
\end{align}
Since $JA(u,v)^t=(\epsilon s+i\mu)(u,v)^t$, both pairs have equal values and opposite normal derivatives at infinity. Since $s\asymp m^4$ and $\mu=O(m)$ the extreme curvature is nonzero, so the metric is not pure gauge. In future ingoing coordinates the Fourier phase removes the singular radial exponential. Both potentials are $\Delta^2$ times smooth fields in regular spin patches. These two powers compensate every horizon pole in the reconstruction operator, and the spin weights cancel on the axis.

\subsection{Recovering the full conformal boundary}
At infinity the two boundary data set the two spin-two projections of the linearized magnetic Weyl tensor $\delta B$ and of its boundary curl to zero. In detail, the magnetic part of the rescaled Weyl tensor $z^{-1}C[\hat g]$ is the Cotton--York tensor up to an orientation sign~\cite{deHaro}; the normal derivative of its electric part is the curl of the magnetic part, by the conformal Bianchi identity. Thus fixing the conformal boundary metric imposes the two curvature data for every $m$. Conversely, the difference of the extreme values determines $\delta B_{\pm\pm}$ in the angular dyad. The normal derivative of the sum then determines $(\operatorname{curl}\delta B)_{\pm\pm}$: the opposite linear frame phases multiply the magnetic difference, which has already vanished.

In the rotating representative the remaining spin-one components $j_\pm=\delta B_{0\pm}$ have pole powers $1+m,1-m$ in opposite orders (Supplemental Material, Sec.~5.3). Boundedness therefore forces both to vanish for $|m|\ge2$. The divergence equation gives $-i\nu\delta B_{00}=0$. Vanishing linearized Cotton allows removal of the boundary variation by a diffeomorphism and conformal rescaling on the simply connected cylinder. Its conformal Killing ambiguity has only $|m|\le1$, so the correction preserves the Fourier character and can be supported in a collar. The fixed-source falloff of $h$ and $\nabla h$ in a physical orthonormal frame is $O(z^3)$, integrable in the symplectic pairing on a horizon-crossing slice.

\subsection{The kernel at growing frequency}
When all extreme Weyl components vanish, the principal dyad can be adjusted to type D through first order: null rotations remove the adjacent components since $\Psi_2=-M/\zeta^3$ is invertible. The Einstein Bianchi identities then give a Killing spinor $\Psi_2^{-1/3}o_{(A}\iota_{B)}$ through first order~\cite{Araneda}. Its divergence deforms the stationary Killing field $X=\Xi\partial_{t_G}$. Writing $X_1$ for the first-order correction, the linearized Killing equation yields
\begin{equation}
 0=\mathcal L_X h+\mathcal L_{X_1}g=-i\nu h+\mathcal L_{X_1}g .
\end{equation}
For a growing mode $\nu\ne0$, so $h$ is pure gauge. The boundary value of $X_1/(i\nu)$ is conformal Killing. There is no growing conformal Killing field on the Einstein cylinder.

\section{The threshold in physical units}
\label{sec:discussion}
For $0\le a/L<1$, the sign of $|\Omega_H|L-1$ is that of $aL-r_+^2$. The real-axis exclusion and the fixed-$m$ count apply separately at every finite $m$, including at equality. The large-$m$ construction requires the excess angular velocity to be fixed before taking the limit. Reflect $\phi$ for negative $a$ and restore units by replacing $a,R,M$ by $a/L,r_+/L,M/L$ and $\omega$ by $\omega L$. The classification concerns exponential modes. Uniform decay and nonlinear evolution require different estimates.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25820342/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820342}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\appendix
\section{Separated potentials and transfer coefficients}\label{app:transfer}
With $x=\cos\theta$ and $p=(1-x^2)U$, put $b=\Xi m$ as in Sec.~\ref{sec:transfer}. The angular potential reads
\begin{align}
G={}&2+2a^2(1-x^2)+\frac{[b-a\nu(1-x^2)]^2}{p}\nonumber\\
 &+\frac{4\Xi^2 x^2+4x[(2U-\Xi)b+a\Xi\nu(1-x^2)]}{p}.
\label{eq:Gpot}
\end{align}
Set $q=\Delta/P^2$, $k=K/P$, and $S=(8\nu r\Delta-2K\Delta')/P^2$ in the radial problem. Then
\begin{align}
 V_\mp&=q\lambda-k^2+V_b\pm iS,\label{eq:Vpm}\\
 V_b&=\frac{(\Delta')^2-(6r^2+\Delta'')\Delta}{P^2}+\frac{r\Delta\Delta'}{P^3}\nonumber\\
 &\quad-\frac{(2r^2-a^2)\Delta^2}{P^4} .
\end{align}
The transmission coefficients are
\begin{equation}
\begin{aligned}
 p_0&=-2\lambda-\lambda^2+20ab\nu+8(1+\lambda)\nu^2\\
 &\quad-8\nu^4-2a^2(\lambda-6+6\nu^2),\\
 p_1&=4[2ab+(2+\lambda)\nu-2\nu^3],\\
 p_2&=-4[-\lambda(1+\lambda)\nu+(2+3\lambda)\nu^3-2\nu^5\\
 &\quad+ab(-3\lambda+8\nu^2)+2a^2((3+\lambda)\nu-3\nu^3)] .
\end{aligned}
\label{eq:pj}
\end{equation}
The four Taylor steps producing these coefficients are given in Supplemental Material, Sec.~3.1 and the algebra record.


\begin{thebibliography}{99}
\bibitem{HawkingReall1999} S. W. Hawking and H. S. Reall, Charged and rotating AdS black holes and their CFT duals, \ax{hep-th/9908109v2}{Sec.~II, Eqs.~(2.5)--(2.7)}.
\bibitem{CardosoDiasYoshida2006} V. Cardoso, O. J. C. Dias, and S. Yoshida, Classical instability of Kerr-AdS black holes and the issue of final state, \ax{hep-th/0607162v2}{Sec.~II, Eqs.~(2.31)--(2.44)}.
\bibitem{CardosoEtAl2014} V. Cardoso, O. J. C. Dias, G. S. Hartnett, L. Lehner, and J. E. Santos, Holographic thermalization, quasinormal modes and superradiance in Kerr-AdS, \ax{1312.5323v1}{Sec.~4, Eqs.~(4.5) and (4.8), Figs.~3, 4, 6 and 7}.
\bibitem{CheslerLowe2019} P. M. Chesler and D. A. Lowe, Nonlinear evolution of the AdS$_4$ black hole bomb, \ax{1801.09711v2}{Table I and Figs.~2--3}.
\bibitem{GreenHollandsIshibashiWald2016} S. R. Green, S. Hollands, A. Ishibashi, and R. M. Wald, Superradiant instabilities of asymptotically anti-de Sitter black holes, \ax{1512.02644v1}{Theorem 1 and Sec.~4}.
\bibitem{GrafHolzegel2023} O. Graf and G. Holzegel, Mode stability for the Teukolsky equations on Kerr-anti-de Sitter spacetimes, \ax{2205.02801v3}{Theorems 1.8, 1.12 and 1.14, Lemma 3.4, and Sec.~5}.
\bibitem{GrafHolzegelErrata} O. Graf and G. Holzegel, \href{https://www-fourier.univ-grenoble-alpes.fr/~grafo/ModestabilityKerradS_CQG_erratum.pdf}{Errata to Mode stability results for the Teukolsky equations on Kerr-anti-de Sitter spacetimes}, items 1--5.
\bibitem{Graf2025} O. Graf, Stationary gravitational modes on Kerr-anti-de Sitter spacetimes, \ax{2506.18524v1}{Theorems 1.1 and 1.2, Eq.~(1.20), Lemmas 2.5--2.8 and 3.1}.
\bibitem{GrafFields2026} O. Graf, \href{https://www.fields.utoronto.ca/talks/Linear-gravitational-instabilities-Kerr-anti-de-Sitter-spacetimes}{Linear gravitational (in)stabilities of Kerr-anti-de Sitter spacetimes}, talk abstract, Fields Institute, May 29, 2026.
\bibitem{BerensGravelyLupsasca2025} R. Berens, T. Gravely, and A. Lupsasca, Gravitational Waves on Kerr Black Holes II: Metric Reconstruction with Cosmological Constant, \ax{2510.07712v1}{Eqs.~(1.6)--(1.19), (2.42)--(2.45), (3.3a)}.
\bibitem{DiasSantos2013} O. J. C. Dias and J. E. Santos, Boundary Conditions for Kerr-AdS Perturbations, \ax{1302.1580v1}{Secs.~2.4 and 3}.
\bibitem{deHaro} S. de Haro, Dual Gravitons in AdS4/CFT3 and the Holographic Cotton Tensor, \ax{0808.2054v1}{Appendix C}.
\bibitem{Araneda} B. Araneda, Symmetry operators and decoupled equations for linear fields on black hole spacetimes, \ax{1610.00736v3}{Sec.~2.4 and Appendix A.3}.
\bibitem{TorchbearerWen2026} J. Wen, M. Liu, and C.-K. Duan, Autonomous theoretical research with persistent memory and blinded verification, Zenodo v1.1.0 (2026), \href{https://doi.org/10.5281/zenodo.25660333}{doi:10.5281/zenodo.25660333}.
\end{thebibliography}
\end{document}